\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Yang's (1991) Second Inequality Improves Uniformly for Dirichlet Eigenvalues in 2D and Higher, with Sharp-Order Yang I and Harrell--Stubbe Remainders},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb R}
\newcommand{\diver}{\operatorname{div}}

\title[Uniform improvement to Yang's inequalities]{Yang's (1991) Second Inequality Improves Uniformly for Dirichlet Eigenvalues in 2D and Higher, with Sharp-Order Yang I and Harrell--Stubbe Remainders}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25687398}{December 27, 2026, 13:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MDQGS.BHJBX}{mathpreprints.org/MDQGS.BHJBX}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove quantitative improvements to H.~C.~Yang's first and second
universal inequalities for Dirichlet eigenvalues in every dimension
$d\ge2$, allowing nonnegative locally integrable potentials. For
Yang's second inequality, we reduce the classical multiplier $1+4/d$
multiplying the arithmetic mean of the first $n$ eigenvalues by the
explicit, rank- and domain-uniform constant $1/(900d^2)$ on every
nonempty open set $\Omega\subset\mathbb{R}^d$, using Dirichlet
min-max values. For Yang's first inequality on every nonempty bounded
open set $\Omega\subset\mathbb{R}^d$, we prove a uniform remainder
of optimal order: at any threshold $s$ above the first eigenvalue,
the deficit normalized by $s$ times the first Riesz mean is at least
$c_d N^{-1/d}$, where $N$ counts the eigenvalues strictly below $s$
and $c_d>0$ depends only on $d$. This yields a sharp-order remainder
of order $n^{-1/d}$, in units of the squared arithmetic mean of the
first $n$ eigenvalues, in the Harrell--Stubbe gap inequality at
every rank $n\ge1$, including repeated eigenvalues; cubes with
zero potential show that both powers of $N$ and $n$ are optimal. The
two proofs start from the same coordinate trace identities: Yang's
second inequality is improved by comparing a weighted spectral kernel
against an approximate Gaussian equation via a spectrally filtered
mixed derivative, while the sharp-order remainder in Yang's first
inequality follows from a local compactness and derivative-recovery
argument on neighboring cubes.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/MDQGS.BHJBX}{mathpreprints.org/MDQGS.BHJBX} and \href{https://github.com/david44hello/paper_yang_inequalities_uniform/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 13:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25687398}{doi:10.5281/zenodo.25687398} (latest \href{https://doi.org/10.5281/zenodo.25687397}{25687397}) \textperiodcentered{} \href{https://github.com/david44hello/paper_yang_inequalities_uniform/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_yang_inequalities_uniform/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

Let $\Omega\subset\R^d$ be nonempty and open, $d\ge2$, and let
$V\ge0$ be locally integrable on $\Omega$. Denote by $\lambda_i$
($i\ge1$) the successive min-max values of the Dirichlet form
\[
             \int_\Omega (|\nabla u|^2+V|u|^2)
\]
on the closure of $C_c^\infty(\Omega)$ in the form norm with mass
added. When the resolvent is compact---in particular, whenever
$\Omega$ is bounded---these are the eigenvalues of the Dirichlet
realization $H$ of $-\Delta+V$, in increasing order with
multiplicities. For $n\ge1$ set
\[
 \bar\lambda_n=\mu_n=\frac1n\sum_{i=1}^n\lambda_i,\qquad
 \nu_n=\frac1n\sum_{i=1}^n\lambda_i^2.
\]
When $\Omega$ is bounded, define the Riesz means and the Yang
deficit at threshold $s\in\R$ by
\[
 R_j(s)=\sum_i(s-\lambda_i)_+^j\quad (j=1,2),\qquad
 Y(s)=4sR_1(s)-(d+4)R_2(s).
\]
Thus Yang's first inequality states $Y(s)\ge0$, and Yang's second
inequality states $\lambda_{n+1}\le(1+4/d)\bar\lambda_n$. Throughout
the paper, positive constants denoted by $c_d,C_d$ may change from
line to line and depend only on the dimension $d$.

Our first main result gives an explicit, rank- and domain-uniform
reduction of the factor $1+4/d$ in Yang's second inequality on
arbitrary nonempty open sets.

\begin{theorem}\label{th:yang2}
Let $\Omega\subset\R^d$ be nonempty and open, $d\ge2$, and let
$V\ge0$ be locally integrable on $\Omega$. For every $n\ge1$,
\begin{equation}\label{eq:target}
       \lambda_{n+1}\le
       \left(1+\frac4d-\frac1{900d^2}\right)\bar\lambda_n .
\end{equation}
\end{theorem}

In particular the same coefficient bounds the successive ratio
$\lambda_{n+1}/\lambda_n$ whenever $\lambda_n>0$. Also if
$\lambda_{n+1}>\lambda_n$, then
\[
   \frac1n\sum_{i=1}^n\frac{\lambda_i}{\lambda_{n+1}-\lambda_i}
             \ge \left(\frac4d-\frac1{900d^2}\right)^{-1}
\]
by scalar convexity, strengthening the Hile--Protter bound. We make
no claim of sharpness for the constant $1/(900d^2)$.

Our second main result quantifies the strictness of Yang's first
inequality and the Harrell--Stubbe gap bound at the sharp surface
order on every bounded open set.

\begin{theorem}\label{th:yang1}
Let $\Omega\subset\R^d$ be nonempty, bounded and open, $d\ge2$, and
let $V\ge0$ be locally integrable on $\Omega$. For every
$s>\lambda_1$ put $N=\#\{i:\lambda_i<s\}$. Then
\begin{equation}\label{eq:main}
 \frac{Y(s)}{s R_1(s)}\ge
 c_d\min\left\{1,\left(\frac{s}{R_1(s)}\right)^{1/d}\right\}
                       \ge c_d N^{-1/d}.
\end{equation}
In particular,
\[
  \frac{d}{d\log s}\log\frac{R_2(s)}{s^{2+d/2}}
                   =\frac{Y(s)}{2 R_2(s)}\ge c_d N^{-1/d}.
\]
Furthermore, for every $n\ge1$ (including repeated eigenvalues),
\begin{equation}\label{eq:gap}
 (1+2/d)^2\mu_n^2-(1+4/d)\nu_n
      \ge \frac14(\lambda_{n+1}-\lambda_n)^2+c_d n^{-1/d}\mu_n^2 .
\end{equation}
The powers of $N$ and $n$ are optimal already on cubes with $V=0$.
\end{theorem}

Here the positive constant $c_d$ is existential and depends only on
$d$. We make no claim on the optimal leading constant in
\eqref{eq:main} or \eqref{eq:gap}, nor do we claim any resolution of
P\'olya's conjecture.

\paragraph{Background and earlier work.}
The classical first and second inequalities are due to
H.~C.~Yang~\cite{Y}; see Ashbaugh~\cite[(3.31)--(3.34)]{A} for an
exposition showing how the first inequality retains the second
moment of the eigenvalues and yields the second by discarding the
variance. Harrell and Stubbe~\cite{HS97} established the abstract
commutator trace identities and universal eigenvalue gap bound
(see~\cite[Corollary~2.3]{HS} for the upper spectral remainder used
here, and Kriebel~\cite{K} for the attribution of the gap bound to
Proposition~6 of~\cite{HS97}). Harrell and
Hermi~\cite[Theorem~2.1]{HH} established the classical monotonicity
of the normalized second Riesz mean for the Dirichlet Laplacian; we
derive the needed spectral identity directly so our proofs are
self-contained.

We use the squared-moment form of the Harrell--Stubbe gap bound as
in Kriebel~\cite[Theorem~1]{K} and Ferudun~\cite[Theorem~1.1]{F}.
For the Dirichlet Laplacian ($V=0$) on bounded open sets,
Kriebel~\cite[Proposition~3]{K} and
Ferudun~\cite[Theorem~1.2, Corollary~1.3]{F} proved qualitative
strictness of Yang's first inequality for thresholds above the
bottom of the spectrum and finite nonattainment of the
Harrell--Stubbe gap bound. See also the discussion on page~2
of~\cite{F} for Ashbaugh's earlier strictness result for Yang's
second inequality, the Cheng--Yang mean-variance formulation of the
gap bound, and the Ashbaugh--Hermi strictness theorem for potentials
bounded below by a positive constant. Qualitative nonattainment
alone gives neither a rank-independent improvement of the factor in
Yang's second inequality nor a quantitative lower bound of order
$N^{-1/d}$ or $n^{-1/d}$ in Yang's first inequality and the gap
bound. Theorems~\ref{th:yang2} and~\ref{th:yang1} supply both
quantitative improvements.

\paragraph{Method and organization.}
Both proofs start from the classical coordinate trace identities and
spectral remainder on bounded open sets, collected in
Section~\ref{sec:coord} together with the exhaustion argument
reducing Theorem~\ref{th:yang2} to bounded $\Omega$.
Sections~\ref{sec:two}--\ref{sec:identity} prove
Theorem~\ref{th:yang2}: we estimate the error in approximating the
eigenfunction gradients by projected coordinate multiples, apply
this in both variables of the projection kernel to obtain an
approximate first-order Gaussian equation in the difference variable
(Section~\ref{sec:two}), control a square-integrable mixed second
derivative of the kernel by a spectral filter
(Section~\ref{sec:freq}), and pair that derivative with the
first-order error to derive the uniform contradiction
(Section~\ref{sec:identity}).
Sections~\ref{sec:local}--\ref{sec:gaps} prove
Theorem~\ref{th:yang1}: we localize the spectral remainder and use a
compactness and derivative-recovery argument on neighboring cubes to
extract a uniform local energy cost across every transition between
high-mass and low-mass cubes (Section~\ref{sec:local}), count such
exposed faces via the Euclidean isoperimetric inequality
(Section~\ref{sec:cubes}), and deduce the gap remainder
\eqref{eq:gap} and its sharpness on cubes (Section~\ref{sec:gaps}).

\section{Bounded-domain reduction and shared coordinate identities}\label{sec:coord}

For Theorem~\ref{th:yang2}, it suffices to prove \eqref{eq:target}
for bounded $\Omega$. Indeed, use the increasing intersections with
balls centered at the origin. Approximate any finite-dimensional
trial space in form norm by approximating a basis with compactly
supported smooth functions. These functions lie in one bounded
intersection, proving convergence of each min-max value by domain
inclusion. On bounded sets the form domain embeds compactly into
$L^2$, and multiplication by smooth functions with bounded value and
gradient preserves it. All the tests below work directly in this
form domain (and in its product form domain on $\Omega\times\Omega$).

Assume now that $\Omega\subset\R^d$ ($d\ge2$) is nonempty, bounded
and open, and let $u_i$ ($i\ge1$) be a real orthonormal eigenbasis
of $H$ with eigenvalues $0<\lambda_1\le\lambda_2\le\cdots$. Write
$x_{ij}=\int_\Omega x u_i u_j$. The weak equation with coordinate
multiples gives
\begin{equation}\label{eq:coord_id}
  \langle u_j,\nabla u_i\rangle=-\tfrac12(\lambda_j-\lambda_i)x_{ij},
  \qquad \sum_j(\lambda_j-\lambda_i)|x_{ij}|^2=d .
\end{equation}
Indeed the form applied to $x_a u_i$ against any test gives
$(H-\lambda_i)(x_a u_i)=-2\partial_a u_i$ weakly (that is,
$\lambda_i x_a u_i-2\partial_a u_i$ as the representing function) by
the product rule, since smooth bounded multipliers with bounded
derivatives preserve the form core and its closure. Pairing with
$u_j$ and with $x_a u_i$ respectively, and using
$-2\int x_a u_i\partial_a u_i=1$ by zero extension, yields
\eqref{eq:coord_id}.

Moreover, for any real $z$, setting $w_i=(z-\lambda_i)_+$,
squaring the first identity in \eqref{eq:coord_id} and summing over
$j$ by Parseval, multiplying the result by $w_i$, and subtracting
$w_i^2$ times the second identity gives
\begin{equation}\label{eq:remainder}
 4\sum_i w_i\|\nabla u_i\|^2-d\sum_i w_i^2
 =\sum_{\lambda_i<z<\lambda_j}
    (z-\lambda_i)(\lambda_j-\lambda_i)(\lambda_j-z)|x_{ij}|^2\ge0 .
\end{equation}
Here the terms with both $\lambda_i<z$ and $\lambda_j<z$ cancel in
pairs by antisymmetry of $(\lambda_j-\lambda_i)$ and symmetry of
$|x_{ij}|^2$, and terms with $\lambda_j=z$ vanish.

\section{Coordinate error and two-point kernels for Theorem~\ref{th:yang2}}\label{sec:two}

We now begin the proof of Theorem~\ref{th:yang2} on a bounded
nonempty open set $\Omega\subset\R^d$. By dilation, scaling the
potential with the Laplacian, take $\bar\lambda_n=1$. Put
\[
 z=\lambda_{n+1},\qquad b_i=z-\lambda_i\quad(i\le n),\qquad
 \delta=1-\tfrac d4(z-1).
\]
Norms of lists sum squared $L^2$ norms over all indices, including
coordinate indices. Applying \eqref{eq:remainder} at threshold $z=\lambda_{n+1}$
(where $w_i=b_i$ for $i\le n$ and $w_i=0$ for $i>n$, with ties at
$z$ vanishing on both sides) gives
\[
 4\sum_{i\le n} b_i\|\nabla u_i\|^2-d\sum_{i\le n} b_i^2
 =\sum_{i\le n<j} b_i(\lambda_j-\lambda_i)(\lambda_j-z)|x_{ij}|^2\ge0 .
\]
Replacing the squared gradient norms on the left by $\lambda_i$
gives Yang's first inequality. Expanding it gives
\begin{equation}\label{eq:var}
 (d+4)\sum_{i\le n}(\lambda_i-1)^2\le4n(z-1)\delta .
\end{equation}
In particular $0\le\delta\le1$ and $1\le z\le 1+4/d\le3$.

Write $P$ for orthogonal projection onto the first $n$ modes and
$Q=I-P$. For $i\le n$ set
\[
 h_i=b_i Q(xu_i),\quad F_i=\nabla u_i+h_i/2,\quad
 J=\sum_{i,j\le n}|\langle u_j,\nabla u_i\rangle|^2,\quad
 U=(u_i)_{i\le n}.
\]
Summing the second coordinate identity in \eqref{eq:coord_id} with
weights $b_i$ gives
\[
 B:=\sum_{i\le n<j} b_i(\lambda_j-\lambda_i)|x_{ij}|^2
      =4n(1-\delta)-2J .
\]
Each internal unordered pair contributes
$(\lambda_j-\lambda_i)^2|x_{ij}|^2$ to the unrestricted sum.
Since $b_i\le\lambda_j-\lambda_i$ across the cutoff and
$\langle \nabla U,h\rangle=-B/2$, we have
\begin{equation}\label{eq:F}
 \|h\|^2\le B,\qquad J\le\|F\|^2
     \le n\delta+J/2-\int_\Omega V|U|^2 .
\end{equation}
Here $PF_i=P\nabla u_i$. In particular $\|F\|^2\le2n\delta$ and
$\int V|U|^2\le n\delta$.

Extend by zero to the whole space. Define
\[
 K(x,y)=\frac1{\sqrt n}\sum_{i\le n}u_i(x)u_i(y),\qquad
 G(x,y)=\frac d{4\sqrt n}\sum_{i\le n} b_i u_i(x)u_i(y).
\]
All kernel norms and integrals use the whole product space. By
\eqref{eq:var},
\[
 \|K\|=1,\quad \langle K,G\rangle=1-\delta,\quad
 \|G-K\|^2\le\delta^2+\tfrac{d}{d+4}(1-\delta)\delta\le\delta,
 \qquad \|G\|\le1 .
\]
Use variables and fields
\[
 r=x-y,\quad R=(x+y)/2,\quad w=r/d,\quad t=|w|^2,\quad q=(1+t)^{-1},
 \qquad L=\nabla_r K,\quad E=L+wK .
\]
The Jacobian has absolute value one and
$\nabla_r=(\nabla_x-\nabla_y)/2$. We have
\begin{equation}\label{eq:rel}
   \|wG\|^2\le1/2,\qquad \|L+wG\|^2\le\delta/2,\qquad
   \|\sqrt q\,E\|^2\le3\delta/2 .
\end{equation}
In fact the entries of $4\sqrt n\,wG$ in the product basis with
row $j>n$ and column $i\le n$ are the coefficients of $h_i$.
The other off-diagonal block is the negative transpose. For
$j,i\le n$ the entries are $(\lambda_j-\lambda_i)x_{ij}$,
of total squared norm $4J$. This proves the first estimate by
$2B+4J\le8n$. In $L+wG$ the block $j>n$, $i\le n$ now contains
the coefficients of $QF_i/(2\sqrt n)$, and the internal entries
are $-(\lambda_j-\lambda_i)x_{ij}/(4\sqrt n)$. Both kernels vanish
in the remaining block $j,i>n$. Thus
\[
     \|L+wG\|^2=\frac{\|F\|^2-J}{2n}+\frac{J}{4n}\le\delta/2 .
\]
Finally $q|E|^2\le |L+wG|^2+|G-K|^2$ pointwise.

\section{Controlling the mixed derivative}\label{sec:freq}

Suppose for a contradiction that
\[
              \eta=\sqrt\delta\le a/60,\qquad a=1/\sqrt d .
\]
In particular $\eta<0.012$. We will estimate
\[
 D=\nabla_x\cdot\nabla_y K=\tfrac14\Delta_R K-\Delta_r K .
\]
The distribution $D$ is in $L^2$ since it involves only a first
derivative on each zero-extended factor. The aim is
\begin{equation}\label{eq:D}
                         \|qD\|\le 1.75 a .
\end{equation}

\subsection*{Two moments}
Put
\[
        b=3q-2=q(1-2t),\qquad c=tq^2=q(1-q),\qquad
        C=\int c K^2,\qquad B_0=\|bK\| .
\]
From \eqref{eq:rel}, $\|\sqrt q E\|\le 1.25\eta$.
Integrating the divergences in $r$ of $qwK^2$ and $qbwK^2$
and substituting $L=E-wK$ gives
\[
 \int bK^2=\frac{2C}d-2\int qK w\cdot E,\qquad
 B_0^2=\frac1d\int (12q-4)cK^2-2\int qb K w\cdot E .
\]
Indeed $\diver_r w=1$ and $w\cdot\nabla_r q=-2c/d$.
On $0\le q\le1$ one has $(12q-4)c\le1$. With $s=q-3/4$ this
expression equals $15/16-s/4-(11+12s)s^2\le15/16-s/4-2s^2$.
Thus $B_0^2\le a^2+2.5\eta B_0$, giving $B_0\le1.05a$.
Adding the identities and using $9c+b+b^2=2$ and $|1+b|\le2$
gives $2\le(9+10/d)C+5\eta$. Therefore
\begin{equation}\label{eq:moment}
                         B_0\le1.05a,\qquad C>0.138 .
\end{equation}

\subsection*{A Dirichlet approximation}
Regard $X=(\partial_j u_i)_{i\le n,\,j\le d}$ as an operator with
$nd$ columns in $L^2(\Omega)$. Then $\|X\|_{\rm op}\le\sqrt z$.
Indeed for each $g\in L^2(\Omega)$ use the unitary Fourier
transform after zero extension. For any scalars $s_i$,
\[
 \left|\left\langle g,\sum_{i\le n}s_i\partial_j u_i\right\rangle\right|^2
 \le \int_{\R^d}\frac{\xi_j^2}{|\xi|^2}|\widehat g(\xi)|^2\,d\xi
                    \left\|\nabla\sum_{i\le n}s_i u_i\right\|^2 .
\]
The last factor is at most $z\sum_i|s_i|^2$. Take the supremum over
unit coefficient vectors separately for each $j$, then sum over $j$.

Define $T=z H^{-1}Q X$, so $\|T\|_{\rm op}\le\sqrt z$ and
$\|T\|_{\rm HS}\le\|X\|_{\rm HS}\le\sqrt n$. The choice of spectral
factor gives
\[
  \|X-T\|_{\rm HS}\le\|F\|\le\sqrt{2n}\,\eta,\qquad
  (H-z)T=z Q(X-T).
\]
In the first $n$ rows in the eigenbasis the error equals the
corresponding coefficient of $F$. For $k>n$ the coordinate
commutator gives the vector identity
\[
  (1-z/\lambda_k)\langle u_k,\nabla u_i\rangle
         =(1-\lambda_i/\lambda_k)\langle u_k,F_i\rangle ,
\]
including a tie at $z$. This proves the error bound.

In kernel notation $D=XX^*/\sqrt n$. Put $D_0=TT^*/\sqrt n$,
which satisfies Dirichlet conditions in both variables. The
Hilbert--Schmidt bounds and the operator norm bounds give
\begin{equation}\label{eq:filtered}
 \|D_0\|\le\sqrt3,\qquad \|D-D_0\|\le5\eta,\qquad
 \|(H_x-z)D_0\|,\ \|(H_y-z)D_0\|\le8\eta .
\end{equation}
Indeed the difference costs at most $2\sqrt{2z}\,\eta$, and each
operator residual at most $z\sqrt{2z}\,\eta$.

\subsection*{Testing the relative equation}
Write
\[
 S=\frac1{\sqrt n}\sum_{i\le n}(\lambda_i-1)u_i(x)u_i(y),
                   \qquad \mathcal V=\tfrac12(V(x)+V(y)).
\]
Then $\|S\|\le4\eta/d$ and $\|\sqrt{\mathcal V}K\|\le\eta$ by
\eqref{eq:var} and \eqref{eq:F}. In the product of the open sets
we have $-2\Delta_r K=K+D+S-\mathcal V K$. Hence for a Dirichlet
form test $\phi$ on the product,
\begin{equation}\label{eq:test}
 \langle D-(1-2t)K,\phi\rangle
   =2\langle E,\nabla_r\phi+w\phi\rangle
                 -\langle S,\phi\rangle+\int\mathcal V K\phi .
\end{equation}
To see this, use the eigenvalue equation in each variable, substitute
$L=E-wK$ and integrate by parts with $\diver_r w=1$.
Product tests used here are finite sums of tensors of form vectors
multiplied by smooth bounded coefficients with bounded derivatives.
They are admissible by approximation in the two form norms.

Put $M=\|qD_0\|$ and let $I$ be the square root of the quadratic
form of $(H_x+H_y)/2$ on $qD_0$. By testing \eqref{eq:filtered} with
$q^2D_0$ and adding the derivative cost we get
\[
       I^2\le3M^2+8\eta M+3/d^2,\qquad
       I\le 3M+2\eta+2/d .
\]
Indeed the cost is $\int|\nabla_r q|^2D_0^2\le3/d^2$.
Both $\|\nabla_r(qD_0)\|$ and $\|\sqrt{\mathcal V}qD_0\|$ are
bounded by $I$. With $\phi=q^2D_0$,
\[
     \|(\nabla_r\phi+w\phi)/\sqrt q\|\le I+2M
\]
since $|\nabla_r q|/\sqrt q\le1$ and $\sqrt q|w|\le1$.
Now \eqref{eq:test}, \eqref{eq:moment} and \eqref{eq:filtered} give
\[
 \begin{aligned}
 M^2&\le(1.05a+5\eta)M+4\eta(I+2M)+4\eta M/d+\eta I\\
    &\le(1.05a+30\eta)M+10\eta^2+10\eta/d\\
    &\le1.55a M+0.13a^2 .
 \end{aligned}
\]
Here $10\eta/d\le(10/(60\sqrt2))a^2$. It follows that
$M\le1.65a$ and $\|qD\|\le M+5\eta\le1.75a$, proving \eqref{eq:D}.

\section{Pairing with the mixed derivative}\label{sec:identity}

Let derivatives of coefficient fields in this section be in $r$.
Set
\[
 v=q^2 w,\qquad f=\diver_r v-2c=qb-4qc/d,\qquad
 A=v\cdot E,\qquad e_f=\tfrac12\int f(KS-\mathcal V K^2),
\]
and denote the symmetric derivative matrix of $v$ by $J_v$.
The key identity is
\begin{equation}\label{eq:virial}
 \begin{split}
 \int A D={}&-C/d+e_f\\
  &+\int K E\cdot(fw-\nabla_r f/2-J_v w+v/d)
                       +\int E^t(J_v-fI_d)E ,
 \end{split}
\end{equation}
where $I_d$ is the identity matrix. The term $-C/d$ stays separated
from zero at scale $1/d$. By \eqref{eq:D} and the special choice of
$v$, both the left side and the other terms on the right are small
at that scale.

To prove the identity, write $A=v\cdot L+cK$ and
$D=\Delta_R K/4-\Delta_r K$. Integrate by parts on the whole space:
\[
 \int A D=\tfrac18\int f|\nabla_R K|^2-\tfrac12\int f|L|^2
                    +\int L^t J_v L+\int K\nabla_r c\cdot L .
\]
Indeed for the center Laplacian integrate once in $R$, then move
$v\cdot\nabla_r$ off $|\nabla_R K|^2$. For the relative Laplacian
the first integration also differentiates $v$ and $c$. Apply this
calculation first to smooth convolutions of the compactly supported
zero extension of $K$. Their mixed derivatives converge to $D$ in
$L^2$, and the other factors require only $H^1$ convergence.

In the product set, add the two Dirichlet equations tested with
$fK$ to obtain
\[
 \tfrac12\int f|\nabla_R K|^2+2\int f|L|^2+2\int K\nabla_r f\cdot L
                              =2\int fK^2+4e_f .
\]
Thus
\[
 \int A D=\tfrac12\int fK^2-\int f|L|^2-\tfrac12\int K\nabla_r f\cdot L
             +\int L^t J_v L+\int K\nabla_r c\cdot L+e_f .
\]
Replace $L$ by $E-wK$. Since $\nabla_r c=J_v w+v/d$, the coefficient
of $K^2$ becomes $f/2-ft+w\cdot\nabla_r f/2-c/d$. Integrating
$\diver_r(f w K^2)$ shows that the integral of the first three terms
against $K^2$ equals $-\int f K w\cdot E$. Collecting terms proves
\eqref{eq:virial}.

\subsection*{The contradiction}
The linear coefficient simplifies to
\[
   fw-\tfrac12\nabla_r f-J_vw+v/d
                     =qw\left(b+q f'(q)/d\right) .
\]
Here $f$ is viewed as the polynomial $3q^2-2q-4q^2(1-q)/d$.
Indeed $-J_vw+v/d=(4qc/d)w$ and $\nabla_r q=-2q^2w/d$.
We have $|f|\le1$ since $f\le q$ and
$-f\le2q-3q^2+2q^2(1-q)\le1$.
Also $|f'(q)|\le6$ from $f'=6q-2-4q(2-3q)/d$.
As $q\sqrt{1-q}\le0.4$, the norm of the linear coefficient
times $K/\sqrt q$ is at most $B_0+2.4/d$.

The eigenvalues of $J_v=(q^2 I_d-4q^3ww^t)/d$ have absolute value
at most $3q^2/d$, and $|f|\le2q$ since
$f/q=3q-2-4q(1-q)/d$. Hence $\|J_v-fI_d\|_{\rm op}\le4q$.
Also $|v|\le q\sqrt q$ and $|e_f|\le2\eta/d+\eta^2/2$.
Consequently \eqref{eq:virial}, \eqref{eq:moment} and \eqref{eq:D}
give
\[
 \begin{aligned}
    0.138a^2<C/d
    &\le1.25\eta(1.75a+1.05a+2.4/d)+2\eta/d+7\eta^2\\
    &\le7.3\eta a .
 \end{aligned}
\]
This contradicts $\eta\le a/60$. Thus
$\delta>1/(3600d)$ on bounded sets. Restoring the mean and using
the exhaustion from Section~\ref{sec:coord} proves
\eqref{eq:target} and completes the proof of
Theorem~\ref{th:yang2}.

\section{Local cost of the spectral remainder for Theorem~\ref{th:yang1}}\label{sec:local}

We now turn to the proof of Theorem~\ref{th:yang1}, with
$\Omega\subset\R^d$ ($d\ge2$) nonempty, bounded and open, and
$V\ge0$ locally integrable on $\Omega$. By dilation, rescaling the
potential along with the Laplacian, take $s=1$ in \eqref{eq:main}.
Write $Y=Y(1)$ and $R_j=R_j(1)$. Let $u_i$ be a real orthonormal
eigenbasis of $H$, $p_i=(1-\lambda_i)_+$ and
$x_{ij}=\int_\Omega x u_i u_j$. Use zero extensions throughout, and
write $P_T$ for the spectral projection through $T$ defined using
the zero-extended eigenvectors in ambient $L^2(\R^d)$, acting
componentwise. Applying \eqref{eq:remainder} at threshold $z=1$ (where $w_i=p_i$)
and adding $4\sum_i p_i\int_\Omega V u_i^2$ yields
\[
 Y=4\sum_i p_i\int_\Omega V u_i^2+
    \sum_{\lambda_i<1<\lambda_j}p_i(\lambda_j-\lambda_i)
                           (\lambda_j-1)|x_{ij}|^2.
\]
Put
\[
   e(x)=\sum_i p_i\left(V u_i^2+|(1-P_2)\nabla u_i|^2\right),\qquad
   m(x)=\sum_i p_i^2 u_i^2.
\]
Since $(\lambda_j-1)/(\lambda_j-\lambda_i)\ge1/2$ for
$\lambda_i<1$ and $\lambda_j>2$, we have $\int e\le Y/2$.
Also $\sum_{\lambda_i\le1}u_i^2\le C_d$ almost everywhere by
Dirichlet heat domination at time one. For clarity, the semigroup
is dominated by the free heat semigroup on absolute values by
the Dirichlet comparison principle and $V\ge0$. Apply the
$L^2$ to $L^\infty$ bound at time $1/2$ on the unit sphere of the
low subspace, undoing the semigroup there at cost at most
$\exp(1/2)$. A countable dense subset suffices.

Fix a grid of half-open cubes of side $l$ large enough for a
smooth compact unit trial of free energy below $1/2$ inside one
cube. Call a cube high if $\int_{\rm cube} m\ge\tau$, and low
otherwise, for fixed $0<\tau<1/4$.

\begin{lemma}\label{lem:edge}
For fixed $d,l,\tau$ there are $r,\gamma>0$ such that any high
cube adjacent by a face to a low cube has $\int_{B_r}e\ge\gamma$
in the ball centered at its center.
\end{lemma}

\begin{proof}
If not, translate and take a sequence, indexed by $k$, with the
two cubes fixed and $e_k\to0$ locally in $L^1$. Write $H_k,V_k$
for the operators and potentials, $P_{k,T}$ for the projections.
All local convergence below is on the ambient space, across
the boundaries as well.

\emph{Low vectors.}
Consider any sequence $u_k$ of bounded norms from
$\operatorname{ran}P_{k,b}$, $0<b<1$ fixed. On every compact set
\[
       \sqrt{V_k}u_k\to0,\qquad
             (1-P_{k,2})\nabla u_k\to0
               \quad\text{in } L^2
\]
by Cauchy--Schwarz with weights $p_i\ge1-b$. The vectors are
bounded in $H^1$, as are $P_{k,2}\nabla u_k$ since the latter
have bounded mass and energies at most twice their squared norms.
By local compactness, after extraction $u_k\to u$ strongly in
$H^1_{\rm loc}$, with $u\in H^2(\R^d)$ by weak compactness of the
projected gradients. This applies simultaneously to $H_k^j u_k$
for all nonnegative integers $j$ by diagonal extraction.

If $v_k=H_k u_k\to v$ locally, then $-\Delta u=v$ on $\R^d$.
Indeed test against $\zeta u_k$ and $\zeta v_k$ for arbitrary
smooth compact $\zeta$. The potential terms vanish by the low
vector bounds. Passage to the limit and integration by parts
give $(-\Delta u-v)u=(-\Delta u-v)v=0$ almost everywhere.
On $\{u=0\}$ the Hessian vanishes almost everywhere by applying
the Sobolev level set property twice. This proves the assertion.
Iterating gives $\|(-\Delta)^j u\|\le b^j\sup_k\|u_k\|$.
By Plancherel the Fourier support is in $|\xi|^2\le b$, so $u$
is real analytic.

\emph{A nonzero limit.}
The fixed high cube supplies a sequence of this kind with nonzero
limit. First choose $b<1$ close enough to one. By the density
bound the part of the integral of $m_k$ from eigenvalues above
$b$ is at most $C_d l^d(1-b)^2$, so the sum of the unweighted
masses through $b$ on that cube is at least $\tau/2$.
The summed gradient energies through $b$ on it are bounded
uniformly. Indeed for each eigenfunction use a fixed smooth
cutoff $\chi$ equal to one there and the identity
\[
   \|\nabla(\chi u_i)\|^2+\int V\chi^2 u_i^2
       =\lambda_i\|\chi u_i\|^2+\int |\nabla\chi|^2u_i^2 ,
\]
then sum using the density bound. Project onto constants on
a fixed sufficiently fine subdivision of the cube. The summed
squared errors are at most $\tau/4$ by the cube Poincar\'e
inequality. Hence for some fixed normalized subcube indicator
$g$ along a subsequence, $\|P_{k,b}g\|^2$ stays bounded below.
Use $u_k=P_{k,b}g$, whose pairing with $g$ is that very number.

\emph{Recovering derivatives.}
Fix this sequence $u_k$ and its nonzero real analytic limit $u$.
Suppose a sequence $w_k\in\operatorname{ran}P_{k,2}$ with uniformly
bounded $L^2$ mass norm has local $L^2$ limit $w$ with Fourier
support in $|\xi|^2\le b$. Extract local strong $L^2$ and weak
$H^1$ limits $w_j$ of $H_k^j w_k$ for all $j$, with $w_0=w$. Then
$w_j=(-\Delta)^j w$. In fact test the equation for $H_k^j w_k$
against $\zeta u_k$. Its potential pairing tends to zero by
Cauchy--Schwarz since the potential energy of each fixed power
stays bounded. By induction $w_j$ is smooth, so integration by
parts gives $(-\Delta w_j-w_{j+1})u=0$. The zero set of the nonzero
analytic function $u$ has measure zero. This proves the induction.

Take a continuous function on $[0,2]$ equal to one on $[0,b]$
and zero above $b'=(1+b)/2$. Applying this function of $H_k$ to
$w_k$ gives the same local $L^2$ limit $w$, by uniform polynomial
approximation on $[0,2]$ (whose error is bounded globally by the
uniform approximation error times the $L^2$ mass norm) and the
Fourier support. The resulting sequence lies below one with a fixed
margin, so converges strongly in $H^1_{\rm loc}$ after extraction
and has locally vanishing potential energy.

Apply this observation to $w_k=P_{k,2}\partial_a u_k$, whose
local limit is $\partial_a u$. Repeat with each recovered low
sequence in place of $u_k$ for differentiation, always retaining
the original analytic witness $u_k$ (and its fixed nonzero limit
$u$) for the tests identifying the powers, even when a recovered
derivative vanishes. The Fourier support of all derivatives stays
in $|\xi|^2\le b$. Thus every finite list of derivatives of $u$,
including $u$ itself, can be recovered along a common subsequence
with strong local $H^1$ convergence and locally vanishing potential
energy.

\emph{Contradiction.}
Every smooth compact function is a finite sum of these derivatives
times smooth compact coefficients. Indeed at each point some
derivative is nonzero by analyticity, so use a finite subcover
of the support, a partition of unity and division. Apply this
to the unit trial inside the low cube, with coefficients supported
inside it. The recovered functions with those multipliers belong
to the varying form domains. They converge to the trial in $H^1$
and have potential energies tending to zero. Normalizing gives
unit tests inside the low cube of energy below $1/2$ for large $k$.
By Jensen applied to $(1-s)_+^2$ their spectral expectations of
$(1-H_k)_+^2$ exceed $1/4$. Each such expectation is at most
the integral of $m_k$ on the low cube by Cauchy--Schwarz. This
contradicts the choice of $\tau$.
\end{proof}

\section{Counting the high cubes}\label{sec:cubes}

Suppose $Y<2R_1$, since otherwise \eqref{eq:main} is immediate.
Then $R_2>2R_1/(d+4)$ and
\[
      \sum_i p_i^4\ge R_1(R_2/R_1)^3\ge A R_1,
                 \qquad A=(2/(d+4))^3,
\]
by Jensen with weights $p_i/R_1$. For the kernel
$T(x,y)=\sum_i p_i^2 u_i(x)u_i(y)$ we have
\[
  \iint |x-y|^2 |T(x,y)|^2\,dx\,dy
           =\sum_{i,j}(p_i^2-p_j^2)^2|x_{ij}|^2\le32R_1 .
\]
Indeed in the half with $\lambda_i<\lambda_j$ the difference is
at most $2p_i(\lambda_j-\lambda_i)$. Use the coordinate identity
\eqref{eq:coord_id} and $\|\nabla u_i\|^2\le1$ on contributing
rows. Thus for $l$ sufficiently large depending only on $d$, at
least $A R_1/2$ of the squared kernel norm comes from $|x-y|\le l$.

Fix such an $l$, also large enough for the trial in
Lemma~\ref{lem:edge}. Since $|T(x,y)|^2\le m(x)m(y)$, the
contribution with $x$ in low cubes to this last integral is at most
$3^d\tau R_2$. Indeed for fixed $y$, up to null sets only the cube
containing $y$ and its immediate neighbors can occur. Fix $\tau$ so
small that $3^d\tau<A/4$. On each high cube the integral in $x$ of
$\int |T(x,y)|^2\,dy$ is at most $C_d l^d$ by orthonormality and
the density bound. There are consequently at least $c_d R_1$ high
cubes.

Their union is bounded. By the Euclidean isoperimetric inequality
there are at least $c_d R_1^{1-1/d}$ exposed faces. Each has a
high cube adjacent to a low one. The balls from
Lemma~\ref{lem:edge} have bounded overlap, counting each high
cube at most $2d$ times. Thus $Y\ge c_d R_1^{1-1/d}$. This proves
\eqref{eq:main} after restoring scale, since $R_1(s)\le s N$.
The logarithmic derivative assertion follows from $R_2'=2R_1$
and $R_2\le sR_1$, including at eigenvalues.

\section{Gaps and optimal order}\label{sec:gaps}

Set $a=\lambda_n$, $b=\lambda_{n+1}$, $h=(1+2/d)\mu_n$ and
$D=h^2-(1+4/d)\nu_n$. At either endpoint $s=a,b$ we have
$Y(s)/(dn)=D-(s-h)^2$ by expansion, also for ties.
Consequently
\[
 D-(b-a)^2/4
   =\big((a+b)/2-h\big)^2+\frac{Y(a)+Y(b)}{2dn}.
\]
If $b\le(1+1/d)\mu_n$ the square alone is at least
$\mu_n^2/d^2$. Otherwise $R_1(b)=n(b-\mu_n)>n\mu_n/d$.
Since at most $n$ eigenvalues are strictly below $b$,
\eqref{eq:main} at $b$ proves \eqref{eq:gap}.

Finally take cubes of side $L\to\infty$, with zero potential
and threshold one. The eigenvalues are $\pi^2|j|^2/L^2$ for
$j\in\{1,2,\ldots\}^d$. For $n=N$ the count and the first two
power sums below one, divided by $L^d$, differ from the
corresponding orthant integrals with frequency density $\pi^{-d}$
by $O_d(L^{-1})$. Indeed cells meeting the unit sphere are in a
layer of thickness $O_d(L^{-1})$, and on the other relevant cells
use the Lipschitz bound. Hence $n\asymp_d L^d$,
$\mu_n=d/(d+2)+O_d(L^{-1})$, $\nu_n=d/(d+4)+O_d(L^{-1})$. The
leading terms in both $D$ and $Y(1)/n$ cancel, while $R_1(1)/n$ and
$R_2(1)/n$ have positive limits. This proves optimality of the
orders and completes the proof of Theorem~\ref{th:yang1}.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}